\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads
\newtheorem*{mainthm}{Theorem}
\kiwititle{The maximizer of Kemeny's constant}{The unique eventual maximizer of Kemeny's constant}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
For all sufficiently large $n$, Kemeny's constant for simple random walk on a connected simple $n$-vertex graph is uniquely maximized by joining two cliques of order $\lfloor(n+1)/3\rfloor$ by a path through the remaining vertices. We first characterize graphs asymptotically attaining $n^3/54$. An electrical comparison then forces the two dense regions to be cliques and the intervening corridor to be a single path.
\end{abstract}
\maketitle

\section*{Introduction}

For simple random walk on a connected simple graph $G$, choose an
independent target from the stationary distribution. The expected
time to hit it, counting time zero, is independent of the starting
vertex. This is Kemeny's constant $K(G)$. Large cliques carry much
of the stationary mass, while a path between them forces a large
resistance. We show that for large orders this construction is
optimal down to the last vertex.

\begin{mainthm}
For every sufficiently large $n$ the maximizer of $K(G)$ among
connected simple graphs on $n$ vertices is unique up to isomorphism.
It consists of two disjoint cliques of order
$\lfloor(n+1)/3\rfloor$ each, joined by a path containing all
remaining vertices as internal vertices.
\end{mainthm}

The qualification on $n$ matters. At $n=7$ the graph above is the
path, with $K=73/6$. Two disjoint triangles joined by a path of two
edges give $K=293/24$ by the electrical identity in Part~I.

Aldous and Fill~\cite[Open Problem 6.13]{AF} conjectured that the
maximum of Kemeny's constant and the maximum relaxation time are
both asymptotic to $n^3/54$. Aksoy, Chung, Tait and Tobin~\cite{ACTT}
settled the relaxation-time question. Shmalo~\cite{Shmalo} settled the
other, proving $K(G)\le n^3/54+(37/8)n^{5/2}$ and a matching
asymptotic lower bound. The first Zenodo version was registered on
13 October 2026 and contains the proof. A ResearchGate record with
the same title was registered on 18 September 2026~\cite{Shmalo}. Shmalo also
determines the leading term for $K_{r+1}$-free graphs and graphs of
chromatic number at most $r$~\cite[Theorem~1.2]{Shmalo}.
Part I follows the same outline as Shmalo's proof for general graphs. Contract clusters
around high-degree vertices, take a spanning tree and bound the
contribution of each tree edge by $s^2/8$, where $s$ counts the
vertices in the clusters.

Breen et al.~\cite{Breen} computed the constant for barbells and
suggested that these graphs were extremal. Faught, Kempton and
Knudson~\cite{ref1} record the belief, based on computation, that barbells maximize $K$.
Our \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a0bc65ddeda6698d1a96c02ac5e8b54129d68ede/research/major-open-problems-2026-12-16/probability/kemeny-aldous-fill-barbell-stability.md}{stability theorem},
\href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/ea25130ac992783c2301563c665183bef8850e92/research/major-open-problems-2026-12-16/probability/kemeny-eventual-exact-barbell.md}{shape argument}
and choice of parameters~\cite{First} were pushed to GitHub
on 17 December 2026. Eriksson's manuscript of 19 December
\cite[Theorems~1 and~2]{Eriksson} proves the same eventual uniqueness
among all connected graphs, identifies the runner-up and characterizes
all graphs within $o(n^2)$ of the maximum. Eriksson's Theorem~3
gives the sharp constant $1/36$ for the single-path structure. If
the deficit is eventually below $(1/36-c)n^2$ for some fixed $c>0$,
two dense ends are joined by a single path of bridges.
The proof here is
asymptotic. The later Lean proof gives the explicit, very coarse
sufficient condition $n\ge10^{40}$.

We include the asymptotic estimate because the losses in its proof
locate two dense regions in any near-maximizer. Part II makes this
stability assertion precise. Part III eliminates defects at the ends
and in the connecting path. Only in Part IV do we optimize over the
two remaining integer parameters. Equation numbers are local to each part.

\Needspace{10\baselineskip}
\section*{Part I. An electrical bound and its leading term}
\setcounter{section}{0}
\renewcommand{\theHsection}{I.\arabic{section}}
\renewcommand{\thesection}{I.\arabic{section}}

\begin{mainthm} For simple connected graphs on \(n\ge2\) vertices and simple random walk, let \(K(G)\) be the mean time to a target sampled from the stationary distribution, independent of the starting vertex. Then
\[
 \max_{|V(G)|=n}K(G)=\frac{n^3}{54}+O(n^{5/2}).
\]
\end{mainthm}
This is Shmalo's estimate~\cite{Shmalo} at the level of the error order.
The issue of exact maximizers is taken up in Parts III and IV.

\section{Electrical identity and degree clustering}

For a connected simple graph let \(m\) be its edge count, \(d_x\) its degrees, and \(R_{xy}\) effective resistance in the network with unit conductance on every edge. The stationary mass is \(\pi_x=d_x/(2m)\). The random-target identity and the commute-time formula~\cite[Corollaries~2.14 and~3.11]{AF} give
\[
 K(G)=\sum_{x,y}\pi_x\pi_y\mathbb E_x T_y
     =\frac1{2m}\sum_{\{x,y\}}d_xd_y R_{xy},
 \tag{1}
\]
where the sum on the right runs over unordered distinct pairs. Also \(R_{xy}\le\operatorname{dist}_G(x,y)\) by sending a unit flow along a shortest path.

Fix a threshold \(h\ge1\). Call a vertex heavy if \(d_x\ge h\); all others are light. Cluster the heavy vertices by joining two of them whenever their closed graph neighborhoods intersect, taking connected components in this overlap graph. For every component \(U\) let \(C_U=\bigcup_{x\in U}N[x]\), include every vertex of this union in the cluster, and let \(s=\sum_U |C_U|\). Clusters are pairwise disjoint; intersecting unions would give an overlap edge between their underlying components. Every cluster induces a connected subgraph. Every neighbor of each heavy vertex in \(C_U\) lies in \(C_U\), and every heavy vertex belongs to exactly one cluster. Thus with \(W_U=\sum_{x\in U}d_x\),
\[
 W_U\le |C_U|(|C_U|-1)\le |C_U|^2. \tag{2}
\]
If there are \(k\) clusters, then \(k\le s/h\).

We will also use the sum-of-diameters bound
\[
 \sum_U\operatorname{diam}(G[C_U])\le4s/h. \tag{3}
\]
Indeed, for two vertices in \(C_U\) choose respective heavy centers whose closed neighborhoods contain them, and a shortest overlap path of \(L\) edges between these two centers. Nonconsecutive centers cannot be adjacent in the overlap graph, so every other neighborhood along this path is pairwise disjoint. Their number is at least \((L+1)/2\) and each has at least \(h\) vertices inside \(C_U\). Each overlap edge gives a walk of length at most two inside the union, with two more steps sufficient at the endpoints. Therefore the distance inside \(G[C_U]\) is at most \(2L+2\le4|C_U|/h\).

\section{Quotient tree bound}

Contract each cluster to one vertex and keep every other vertex unchanged. Discard loops and choose any spanning tree of the connected quotient. The tree has \(n-s+k-1\) edges, and we give each cluster vertex mass \(W_U\), all other vertices zero. For heavy \(x\in U\), \(y\in V\), a quotient tree path from \(U\) to \(V\) lifts to a walk from \(x\) to \(y\) along one representative edge per tree edge, plus routes inside each cluster encountered. It encounters each quotient vertex at most once and accordingly, by (3),
\[
 R_{xy}\le d_{\mathrm{tree}}(U,V)+4s/h .
\]
This covers pairs within one cluster as well, by interpreting the tree distance as zero. In (1), pairs with a light endpoint contribute at most \(n\sum_{\mathrm{light}\ x}d_x\le n^2h\), using \(R_{xy}\le n-1\), summing the other endpoint's degree and dividing by \(2m\). The error from replacing each heavy pair's resistance by the quotient-tree distance is at most \((4s/h)m\le2n^3/h\), since \(\sum_{\{x,y\}}d_xd_y/(2m)\le m\).

The weighted sum of tree distances equals the sum over tree edges of the product of the masses on its two sides. For an edge cutting the cluster sizes into total \(a,b\) on the two sides (\(a+b=s\)), write \(W_L,W_R\) for the corresponding masses. By (2), \(W_L\le a^2\), \(W_R\le b^2\). Also \(W_L+W_R\le2m\). Thus every edge contributes to our bound for (1) at most
\[
 \frac{W_LW_R}{2m}\le
 \frac{W_LW_R}{W_L+W_R}\le\frac{a^2b^2}{a^2+b^2}
 \le\frac{(a+b)^2}{8}=\frac{s^2}{8}.
\]
The term is zero if either side has zero mass. The middle comparison uses monotonicity in each nonnegative mass. For the last inequality, with \(a+b\) fixed, \(a^2b^2/(a^2+b^2)=(ab)^2/((a+b)^2-2ab)\) increases in \(ab\) and is maximized at \(a=b\).

Combining the tree-edge count, \(k\le s/h\), and the two errors gives
\[
 K(G)\le \frac{(n-s)s^2}{8}+n^2h+\frac{17n^3}{8h}
 \le \frac{n^3}{54}+n^2h+\frac{17n^3}{8h}.
\]
Here \((n-s)s^2/8\) on \(0\le s\le n\) has unique maximum \(n^3/54\) at \(s=2n/3\). Choosing \(h=\sqrt n\) proves the stated upper bound.

\section{Lower bound and exact scope}

Take two disjoint cliques of size \(p=\lfloor n/3\rfloor\) and join one vertex of each with a path having \(r=n-2p\) internal vertices. Every cross-clique unit current must traverse all \(r+1\) bridge edges of the joining path, so every cross-clique resistance is at least \(r+1\). Each clique has total degree \(p(p-1)+1\). Thus the cross-clique terms in (1) alone give
\[
 K(G)\ge (r+1)\frac{(p(p-1)+1)^2}{2p(p-1)+2(r+1)}
        =\frac{n^3}{54}-O(n^2).
\]
This is the classical barbell lower bound, reproduced here in its simple electrical form.

\Needspace{10\baselineskip}
\section*{Part II. Stability}
\setcounter{section}{0}
\renewcommand{\theHsection}{II.\arabic{section}}
\renewcommand{\thesection}{II.\arabic{section}}

\begin{mainthm} For a sequence of simple connected graphs \(G=G_n\) on \(n\to\infty\) vertices, the following are equivalent.

\begin{enumerate}
\item \(K(G)=(1/54+o(1))n^3\).
\item There are disjoint vertex sets \(C_1,C_2\) with \(|C_i|=(1/3+o(1))n\), whose induced subgraphs are missing only \(o(n^2)\) edges from the respective cliques, and with \(\operatorname{dist}_G(C_1,C_2)=(1/3+o(1))n\).
\end{enumerate}
\end{mainthm}

Such graphs have a shortest connecting path through all but \(o(n)\) remaining vertices. After deleting those \(o(n)\) other vertices, adding the missing clique edges, and deleting at most \(O(n)\) extraneous attachment edges, the resulting graph is a barbell with both clique sizes and joining-path length \((1/3+o(1))n\). The distance condition in (2) is material: edit closeness alone does not rule out a shortcut.

\section{Necessity}

Use the degree clustering and quotient spanning tree from Part I with \(h=\sqrt n\). Write \(s\) for the total cluster size, \(k=O(\sqrt n)\) for their number, \(W_U\) for their heavy degrees, and \(m=|E(G)|\). Part I proved
\[
 K(G)\le \sum_{e\in E(\mathrm{tree})}\frac{W_L(e)W_R(e)}{2m}+O(n^{5/2})
 \le \frac{(n-s)s^2}{8}+O(n^{5/2}).
\]
Since \(x\mapsto(1-x)x^2/8\) on \([0,1]\) has the unique maximum \(1/54\) at \(x=2/3\), assumption (1) forces \(s/n\to2/3\). The quotient tree has \(n-s+k-1=(1/3+o(1))n\) edges. Some edge therefore has \(W_LW_R/(2m)\ge(1/18-o(1))n^2\), by the first displayed inequality and averaging. Its upper bound \(s^2/8=(1/18+o(1))n^2\) shows this edge is asymptotically saturated.

Write \(a,b\) for the total cluster sizes on its two sides, \(a+b=s\). Equality in \(a^2b^2/(a^2+b^2)\le s^2/8\) on the normalized compact domain is possible only at \(a=b\); hence \(a,b=(1/3+o(1))n\). Equality in the remaining bounds \(W_LW_R/(2m)\le W_LW_R/(W_L+W_R)\le a^2b^2/(a^2+b^2)\) at this positive limiting point requires \(W_L=a^2,\ W_R=b^2,\ 2m=W_L+W_R\), because \(UV/(U+V)\) strictly increases in each coordinate for \(U,V>0\). Applying this argument to normalized subsequential limits gives
\[
 W_L=(1/9+o(1))n^2,\quad W_R=(1/9+o(1))n^2,\quad 2m=(2/9+o(1))n^2 .
\]
On each side, the inequalities
\[
 W_L\le\sum_{U\text{ on left}}|C_U|^2
       \le \left(\max_{U\text{ on left}}|C_U|\right)a\le a^2
\]
and their right counterparts yield a largest cluster \(C_1,C_2\) of sizes \(a-o(n), b-o(n)\), respectively. The other clusters' total size is \(o(n)\), so their total heavy degrees are \(o(n^2)\). Each of the two largest clusters therefore has heavy degree mass \((1/9+o(1))n^2\). All neighbors of those heavy vertices stay in their own cluster, which shows that each induced subgraph has at least half the respective mass in edges. Thus each is an almost-clique.

Light vertices have aggregate degree \(O(n^{3/2})\), and the smaller clusters aggregate heavy degree \(o(n^2)\). All resistance terms involving such vertices contribute \(o(n^3)\) by the bound \(R_{xy}<n\) and identity (1) of Part I. Same-cluster resistance contributions are also \(o(n^3)\) because the two main cluster diameters are \(O(\sqrt n)\). Let \(D=\operatorname{dist}_G(C_1,C_2)\). Every cross-cluster resistance is at most \(D+O(\sqrt n)\), by joining two internal routes to a shortest set-to-set path. Their contribution is at most \((1/18+o(1))n^2(D+O(\sqrt n))\), since the ratio of the product of their heavy degree masses to \(2m\) was determined above. Thus (1) forces \(D\ge(1/3-o(1))n\). Since the internal vertices of a shortest set-to-set path avoid both clusters, \(D-1\le n-|C_1|-|C_2|=(1/3+o(1))n\). This proves (2).

\section{Sufficiency and the corridor structure}

Under (2), take an actual shortest path \(p_0,\dots,p_D\) from \(C_1\) to \(C_2\). Its internal vertices are outside both sets and use all but \(o(n)\) other vertices. Let \(E\) consist of those exceptional vertices. The path is chordless, and each set \(C_i\) can be adjacent only to the internal path vertex next to it, since another edge between that set and the path would shorten the set-to-set distance.

For each nonempty connected component \(U\) of \(G[E]\), assign to its attachments outside \(E\) their path indices, treating all of \(C_1\) as index 0 and all of \(C_2\) as index \(D\). The span between the smallest and largest such indices is at most \(|U|+1\): two attachment vertices can be joined through \(U\) in at most \(|U|+1\) steps, so any larger span admits a shortcut from \(C_1\) to \(C_2\). This includes \(C_i\) attachments not equal to \(p_0,p_D\), because the shortest distance is between the entire sets. Summing these spans covers at most \(2|E|=o(n)\) path edges. Every internal path edge not covered by a span, apart from the first and last edges, is a bridge separating \(C_1,C_2\): assign each component of \(E\) to its unique attachment side, and use that no other path or clique edge can cross this cut. Thus any cross-cluster unit current must traverse at least \(D-o(n)\) distinct unit-resistance bridges, and every cross-cluster resistance is at least \(D-o(n)\).

Each clique has degree mass \((1/9+o(1))n^2\), and the total degree sum is \((2/9+o(1))n^2\), because the path and its remaining endpoint attachments have only \(O(n)\) edges, edges involving \(E\) number at most \(n|E|=o(n^2)\), and there is no edge between the cliques. The lower bound on cross resistance and the commute identity give \(K(G)\ge(1/54-o(1))n^3\). The all-graph upper bound supplies the reverse asymptotic.

Finally, after deleting \(E\), only the induced almost-cliques and corridor path with the described endpoint attachments remain. Filling in each clique and retaining only one edge in each attachment yields the claimed barbell by the stated edits.

\Needspace{10\baselineskip}
\section*{Part III. Exact shape}
\setcounter{section}{0}
\renewcommand{\theHsection}{III.\arabic{section}}
\renewcommand{\thesection}{III.\arabic{section}}

\begin{mainthm} For all sufficiently large integers \(n\), every maximizer of the ordinary (non-lazy) simple random walk Kemeny constant over connected simple \(n\)-vertex graphs is a barbell: two vertex-disjoint complete graphs joined by a simple path with all other vertices internal to the path, with no additional edges. The clique orders and the number of internal path vertices are all \(n/3+o(n)\).
\end{mainthm}

The input is the sharp asymptotic and its structural near-equality theorem in Parts I and II. The present proof upgrades approximate cliques, and a corridor containing almost all the remaining vertices, to the exact structural extremum.

\section{Normalization and the long-distance input}

Let \(M=2|E(G)|=\sum_v d_v\), let \(R_{xy}\) denote effective resistance with all edge conductances \(1\), and write
\[
 K(G)=\frac{1}{M}\sum_{x<y}d_xd_yR_{xy}.
\]
Indeed, average the random-target identity over an independent stationary start, then symmetrize the hitting times and apply the commute identity \(H_{xy}+H_{yx}=M R_{xy}\).

Argue by contradiction along an infinite sequence of nonbarbell maximizers of order \(n\to\infty\). All statements below are on this sequence, and all comparisons using \(o(\cdot)\) are uniform over the indicated endpoint choices. Parts I and II give \(K(G)=(1/54+o(1))n^3\) and disjoint sets \(C_1,C_2\) of sizes \(n/3+o(n)\), each missing only \(o(n^2)\) internal clique edges, and with set distance \(D=n/3+o(n)\). A shortest set-to-set path with endpoint indices \(0,D\) uses \(D-1\) vertices outside the two sets. Only \(o(n)\) exceptional vertices remain. The only possible direct edges from a set to an internal path vertex are from \(C_1\) to index \(1\) and from \(C_2\) to index \(D-1\), since otherwise the set distance would be less than \(D\). The path has no chords, and the two sets have no cross edges. It follows by edge counting that
\[
 \sum_{v\in C_i}d_v=(1/9+o(1))n^2,\qquad
 M=(2/9+o(1))n^2. \tag{1}
\]
All edges incident to an exceptional vertex contribute only \(o(n^2)\).

For clarity recall the separating-bridges argument from stability. Treat whole sets \(C_1,C_2\) as boundary indices \(0,D\) for the purpose of counting attachments. If a connected component of the exceptional induced graph has \(r'\) vertices, then its extreme attachment indices differ by at most \(r'+1\), else that component shortens the set-to-set path. Outside the union of the intervals between these indices no exceptional component bypasses the relevant corridor edge. Other than the first and last edges (which may have parallel attachments to their terminal sets in this description), every such unbypassed path edge is a bridge separating all of \(C_1\) from all of \(C_2\). The union of the bypassed edge intervals has size at most \(2\sum r'=o(n)\). Thus there are \(D-o(n)=n/3-o(n)\) distinct separating unit bridges. Every vertex at graph distance at most 2 from \(C_i\) is on the \(C_i\) side of all but at most two of these bridges: a path of length at most 2 from that vertex to \(C_i\) must traverse each bridge separating it from \(C_i\). All unit flows from that vertex to any vertex in \(C_{3-i}\) carry a unit of current on every remaining separating bridge, giving the uniform bound
\[
 R_{xy}\ge n/3-o(n)
 \quad\text{if }\operatorname{dist}(x,C_i)\le2,\ y\in C_{3-i}. \tag{2}
\]

\section{Short missing edges near a heavy end must be added}

For a missing edge \(xy\), set \(S_x=\sum_i d_i R_{xi}\) with resistances in \(G\). Write \(G'=G+xy\), and denote its resistances by \(R'_{ij}\). On the orthogonal complement of the all-ones vector, Sherman–Morrison applied to the graph Laplacian shows
\[
 R'_{ij}
 =R_{ij}-\frac{\langle e_i-e_j,L^{-1}(e_x-e_y)\rangle^2}{1+R_{xy}}.
\]
The inner product is a potential difference in the unit-current experiment from \(x\) to \(y\). By the maximum principle the two terminals give the maximum and minimum potential, so its absolute value is at most \(R_{xy}\). In particular \(R'_{ij}\ge R_{ij}-R_{xy}^2\) for every \(i,j\). The degree gains are one at \(x\) and \(y\). At the old resistances they increase the unnormalized numerator by \(S_x+S_y+R_{xy}\). For the resistance loss, the sum of products of the new degrees over unordered distinct pairs is at most \((M+2)^2/2\). Consequently
\[
 K(G')-K(G)\ge
 \frac{S_x+S_y+R_{xy}-2K(G)}{M+2}
   -\frac{M+2}{2}\,R_{xy}^2. \tag{3}
\]
When both endpoints have distance at most 2 to the same original \(C_i\), (1)–(2) imply \(S_x,S_y\ge (1/27-o(1))n^3\). Thus the first numerator in (3) is at least \(n^3/40\) for all sufficiently large \(n\), since its leading lower bound is \(n^3/27\). As \(M+2\le n^2\), every missing edge of this type with \(R_{xy}\le 1/(10\sqrt n)\) is strictly profitable: the positive term is at least \(n/40\) and the loss at most \(n/200\). Such an edge contradicts extremality.

For each original \(C_i\), throw out the \(o(n)\) vertices with at least \(|C_i|/4\) missing internal neighbors. Every pair of remaining vertices has \(\Omega(n)\) common neighbors among the retained vertices. The parallel two-edge unit-flow bound is \(R_{xy}\le 2/(\#\text{ common neighbors})\) (split the unit current uniformly over the edge-disjoint two-edge paths). Thus (3) forces every pair of remaining vertices to be adjacent. Take a maximal clique \(A_i\) containing this retained clique, independently for \(i=1,2\). Every vertex of \(A_i\) is within one edge of \(C_i\); hence these maximal cliques are disjoint and at distance \(n/3+o(n)\) from each other (lower bound \(D-2\), upper bound by the number of vertices outside both plus one). Each \(A_i\) has size \(n/3+o(n)\): it contains all but \(o(n)\) vertices of its \(C_i\), and the original path and exceptional decomposition permits only \(1+o(n)\) vertices outside \(C_1\cup C_2\) having any neighbor in \(C_i\), and none in \(C_{3-i}\).

An outside vertex \(z\notin A_i\) cannot have \(40\sqrt n\) or more neighbors in \(A_i\). Otherwise maximality gives a vertex \(y\in A_i\) nonadjacent to \(z\). The same two-edge path bound gives \(R_{zy}\le 1/(20\sqrt n)\). Since \(y\) has distance at most 1 to \(C_i\) and \(z\) at most 2, this missing edge would be profitable by (3). We have established
\[
  \max_{z\notin A_i}|N(z)\cap A_i|<40\sqrt n. \tag{4}
\]

\section{Every vertex lies in the two cliques or the shortest corridor}

Choose a shortest path \(p_0,\ldots,p_\ell\) between \(A_1,A_2\). Let \(G_0\) be the subgraph consisting only of the two complete graphs \(A_1,A_2\) and these specified path edges. Let \(r=n-|V(G_0)|=o(n)\). Denote by \(e_+\) the number of edges of \(G\) absent from this core (including edges touching any of its omitted vertices).

No path chord is possible. Only \(p_1,p_{\ell-1}\) among interior vertices can have neighbors in the corresponding cliques, with at most \(80\sqrt n\) total attachments by (4). The cliques have no cross edges. One omitted vertex is adjacent to at most three interior path vertices: its earliest and latest such neighbors have index difference at most two, by shortestness. It has at most \(80\sqrt n\) clique neighbors by (4). The omitted vertices span at most \(r(r-1)/2\) edges. Therefore
\[
 e_+=O\bigl(r^2+\sqrt n(r+1)\bigr). \tag{5}
\]

We use an elementary normalization comparison. Write \(M_0=2|E(G_0)|\); extend the degrees \(d^0\) by zero on the omitted vertices. Then \(d_i=d_i^0+\delta_i\) with \(\delta_i\ge0\), \(\Xi=\sum_i\delta_i=2e_+\), and \(M=M_0+\Xi\). Rayleigh monotonicity gives \(R^G_{ij}\le R^{G_0}_{ij}\) for old pairs, and \(R^G_{ij}\le n\) for all pairs. Expanding the degree products, the cross-increment weight is at most \(M_0\Xi\) and the quadratic increment weight at most \(\Xi^2/2\). This yields
\[
 K(G)\le \frac{M_0K(G_0)+n(M_0\Xi+\Xi^2/2)}{M_0+\Xi}
          \le K(G_0)+2n e_+. \tag{6}
\]
Moreover, if old cross-pair resistances between the two cliques are uniformly reduced by at least \(\kappa\) from those in \(G_0\), then both right sides can be reduced by \(\kappa W_1^0W_2^0/(M_0+\Xi)\), where \(W_i^0=\sum_{v\in A_i}d_v^0\).

If \(r\ge1\), form a new graph \(B\) of order \(n\) by inserting \(r\) new vertices into one path bridge of \(G_0\). Its old degrees are unchanged; old-pair resistances never decrease, and those between \(A_1\) and \(A_2\) gain exactly \(r\) by the series law. Ignoring the positive terms contributed by new vertices,
\[
 K(B)-K(G_0)
 \ge \frac{r(W_1^0 W_2^0-2K(G_0))}{M_0+2r}
 =\Omega(n^2r). \tag{7}
\]
Here \(W_i^0=(1/9+o(1))n^2\), \(M_0=(2/9+o(1))n^2\), and \(K(G_0)=O(n^3)\) by the same weighted-resistance formula and \(R\le n\). On the other hand, (5) gives \(2ne_+=o(n^2r)\) uniformly over \(1\le r=o(n)\): divide its terms by \(n^2r\) and use \(r/n=o(1)\), \(1/\sqrt n=o(1)\), \(1/r\le1\). This contradicts maximality by (6)–(7). Thus \(r=0\) for all sufficiently large terms of the sequence.

\section{Each end has a unique path attachment}

Now \(G_0\) spans all \(n\) vertices and \(e_+=O(\sqrt n)\). If there is any extra edge, the adjacent interior path vertex at at least one end, say \(p_1\), has two distinct neighbors \(a,b\) in its end clique \(A_1\). For any \(x\in A_1\), average two unit flows inside the clique, from \(x\) to \(a\) and from \(x\) to \(b\) (use the zero flow when the source equals one destination). Their average energy is at most \(2/|A_1|\), by convexity of squared current, since every distinct pair in the complete graph of order \(|A_1|\) has resistance \(2/|A_1|\). Send the half units onward via \(ap_1,bp_1\), costing \(1/2\). This yields a unit flow from \(x\) to \(p_1\) on the first-clique and attachment edges of energy at most \(1/2+2/|A_1|\).

For any \(y\in A_2\), concatenate this with the minimum-energy flow from \(p_1\) to \(y\) along the remainder of \(G_0\), whose edges are disjoint from the preceding flow. In \(G_0\) the unique attachment edge \(p_0p_1\) and the remaining corridor are in series with the first clique; all unit \(x\)-to-\(y\) flows traverse that first edge, and the portion from \(p_1\) to \(y\) costs at least the minimum energy on the remainder. Thus the constructed flow improves on \(R^{G_0}_{xy}\) by at least \(1-(1/2+2/|A_1|)\ge 1/3\), uniformly in \(x,y\), for large \(n\). The sharpened form of (6) now gives
\[
 K(G)\le K(G_0)+O(n^{3/2})-\frac{W_1^0W_2^0}{3(M_0+\Xi)}
        <K(G_0),
\]
since the last term is \(\Theta(n^2)\). This contradicts maximality since \(G_0\) is now itself an \(n\)-vertex competitor. The other end is identical. Hence \(G=G_0\) on all sufficiently large terms of the assumed nonbarbell sequence, a contradiction.

\Needspace{10\baselineskip}
\section*{Part IV. Choosing the clique sizes}
\setcounter{section}{0}
\renewcommand{\theHsection}{IV.\arabic{section}}
\renewcommand{\thesection}{IV.\arabic{section}}

Write $a,b$ for the clique orders and $\ell=n-a-b+1$ for the path length. We now maximize within the class identified by Part III. Faught–Kempton–Knudson, §3.1, Theorem 3.4 and Corollary 3.6~\cite{ref1}, give an exact equivalent formula for the family and state just before Corollary~3.5 of the preprint which parameters are optimal when \(3\mid n\). The short proof below handles all residue classes for sufficiently large \(n\).

\section{Exact resistance formula}

Let \(I=\ell-1=n-a-b\) be the number of internal path vertices, and let \(w_j=j^2-j+1\), \(D_j=2(j-1)^2/j\), \(T_j=[w_j^2-j^2-(j-1)^3]/j\). For a clique of order \(j\) in the barbell, these are respectively its degree mass, the degree-weighted resistance sum from its path attachment, and the degree-product-weighted resistance sum over its internal unordered pairs. The attachment has degree \(j\), the remaining \(j-1\) vertices have degree \(j-1\), and every distinct pair inside the clique has resistance \(2/j\). Direct circuit series and the weighted-resistance formula give
\[
\begin{split}
 K(n;a,b)&=\frac{N}{w_a+w_b+2I},\\
 N&=\ell w_a w_b+D_a w_b+D_b w_a+T_a+T_b\\
   &\hspace{1em}+(w_a+w_b)I\ell+2I(D_a+D_b)+\frac23 I\ell(\ell-2). \end{split}\tag{1}
\]
The three groups in \(N\) count cross-clique and same-clique pairs, clique–corridor pairs, and pairs of internal corridor vertices. For example, each of the \(I\) internal path positions \(i\) has degree two and distances \(i,\ell-i\) to the attachment vertices; two corridor vertices have resistance their separation. This proves (1) without relying on a choice of indexing in the cited formula.

\section{Concentration at balanced clique sizes and integer comparisons}

Put \(q=(a+b)/n\) and \(u=(a-b)/(2n)\), and let \(x=q/2,L=1-q\). Parts II and III imply that every maximizing barbell is in a fixed small neighborhood of \((q,u)=(2/3,0)\), for all sufficiently large \(n\). Interpret (1) as a smooth real rational formula there. As a function of \((q,u,1/n)\), \(n^{-3}K\) has no poles on a neighborhood of \((2/3,0,0)\): divide its numerator and denominator by \(n^5\) and \(n^2\), respectively, substitute \(a=n(x+u),b=n(x-u)\), and note that \(x\pm u>0\) and that the denominator at \(1/n=0\) is \(2(x^2+u^2)>0\). All expansions below therefore hold uniformly with two derivatives on a smaller closed neighborhood, or with any fixed finite number of derivatives.

The leading term is
\[
 F(q,u)=L\,\frac{(x^2-u^2)^2}{2(x^2+u^2)}.
\]
At \(u=0\), its second derivative in \(u\) is \(-3L<0\), and remains strictly negative throughout a sufficiently small neighborhood. Thus the rational formula for all large \(n\) is strictly concave in \(u\) at fixed \(q\) on this neighborhood. It is also even in \(u\). Any maximizing integer pair must have \(|a-b|\le1\), since a move toward zero imbalance holding \(a+b\) fixed stays in the neighborhood and improves the objective otherwise.

For either possible half-imbalance \(\delta=|a-b|/2\in\{0,1/2\}\), put \(s=a+b\). At \(u=\delta/n\) the first two orders of (1) are
\[
 K(n;a,b)=n^3 F_0(q)+n^2 F_1(q)+O(n),
 \qquad F_0(q)=\frac{Lq^2}{8},\qquad
 F_1(q)=\frac{x^2-Lx+L^2}{2}. \tag{2}
\]
For \(F_1\), the first two normalized numerator coefficients at \(u=0\) are \(Lx^4\) and \(x^4-2Lx^3+2x^2L^2\), and the corresponding denominator coefficients are \(2x^2\) and \(2(L-x)\). By evenness, replacing \(u=0\) by \(\delta/n\) has no effect on these two orders. The remainder in (2) also holds with its \(q\)-derivatives. Since \(F_0''(2/3)=-1/4\) and \(F_1'(2/3)=-1/12\), the continuous maximizing \(s\) on either fixed-\(\delta\) branch is \(s_*=2n/3-1/3+O(1/n)\). This follows by the implicit function theorem, or differentiating (2) and solving for \(q\) in a neighborhood on which \(F_0''\) is bounded away from zero. The actual rational formula on each branch is strictly concave in \(s\) there. Every discrete maximizer on the parity branch is therefore among the first grid point on either side of its continuous maximum (including the maximum itself if it lies on the grid). In particular all global maximizing \(s\) satisfy \(s-2n/3=O(1)\).

Compare bounded deviations \(h=s-2n/3\). Analytic Taylor expansion of (1), using \(F_{uu}(2/3,0)=-1\), gives
\[
  K(n;a,b)=\frac{n^3}{54}+\frac{n^2}{18}
   +n\left[C-\frac{(h+1/3)^2}{8}
                  -\frac{\mathbf 1_{\{s\text{ odd}\}}}{8}\right]+O(1). \tag{3}
\]
Here \(C\) is independent of \(h,\delta\): the \(n^{-2}\) coefficient of \(n^{-3}K\) at \((q,u)=(2/3,0)\) is a constant, \(n^3F_0\) contributes \(-nh^2/8\), \(n^2F_1\) contributes \(-nh/12\), and the transverse second derivative contributes \(-n\delta^2/2=-n\mathbf 1_{\{s\text{ odd}\}}/8\); complete the square. For \(n=3k\) or \(3k+1\) the penalty in (3) is uniquely smallest at \(s=2k\), so \(a=b=k\).

For \(n=3k+2\), the tied candidates \((a,b,\ell)\) are
\[
 B_0=(k,k,k+3),\quad B_1=(k,k+1,k+2),\quad B_2=(k+1,k+1,k+1).
\]
For exact comparison, write each (1) as \(\mathcal N/\mathcal D\) with \(\mathcal N=3abN\) and \(\mathcal D=3ab(w_a+w_b+2I)\). Substituting these parameters into (1) gives
\begingroup\small
\[
\begin{array}{@{}c@{\quad}c@{\quad}c@{}}
\text{difference}&\text{cross-multiplied numerator as a polynomial in }k
 &\text{denominator}\\
K_{B_1}-K_{B_0} & -30k^8+36k^7+150k^6+414k^5+24k^4-162k^3-432k^2 & \mathcal D_{B_1}\mathcal D_{B_0}\\
K_{B_2}-K_{B_0} & 12k^8+84k^7+516k^6+1128k^5+660k^4-780k^3-1188k^2-432k & \mathcal D_{B_2}\mathcal D_{B_0} .
\end{array}
\]
\endgroup
Both denominators have leading term \(36k^8\), so the differences converge to \(-5/6\) and \(1/3\), respectively. Thus \(B_2\) is the unique winner in this residue class, giving \(a=b=k+1\). Together the three cases prove the asserted parameters.

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The 74 Lean modules prove the leading term, the stability equivalence
and the edit estimate. They prove the barbell shape and the unique
maximizing orders for $n\ge 10^{40}$. This cutoff belongs to the formal proof.
The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/S0007-SCOPE.md}{formalization notes}
in the \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/graphs-and-algorithms/s0007-kemeny-eventual-barbell/PROOF.md}{archived version}~\cite{Archive}
give the precise scope and sources of the Lean proof.

\kiwideclarations{Archive}{the theorems}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}